\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[a4paper,textwidth=155mm,textheight=239mm,centering,headsep=7mm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,
 pdfauthor={Shuaipu Cheng},
 pdftitle={Lonely times for modular geometric progressions and escape through moving intervals}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\dist}[1]{\lVert #1\rVert_{\T}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\src}[3]{\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/#1/lean/Conjectures/LonelyRunner/#2.lean}{\texttt{#3}}}
\allowdisplaybreaks[1]
\title[Lonely times and moving intervals]{Lonely times for modular geometric progressions\\ and escape through moving intervals}
\author{Shuaipu Cheng}
\address{Wuhan University}
\email{2025202010032@whu.edu.cn}
\date{}
\begin{document}
\begin{abstract}
Let $t$ be uniform on $[0,1)$. We study the probability that every $v_i t$ stays more than $1/N$ from an integer. For integers $1\le m<N$, $P\ge2$ and fixed integer $b\ge2$, take positive integers $v_i\equiv b^iv_0\pmod P$ for $0\le i<m$, with $\gcd(v_0,P)=1$. For each $i$, let $d_i$ be the least positive gap to a later exact equality $v_{i+d_i}=b^{d_i}v_i$, with $d_i=\infty$ if none exists. Conditional on $Pt$ modulo one, the safe proportion is $\exp(-(2/N)\sum_i(1-b^{-d_i}))$ up to an $L^1$ error of size $O_b((\log N+(m-\log_b P)_+)/N)$. Separate examples force each error term, even for distinct speeds coprime to $P$ and $\gcd(b,P)=1$. For $m=N-1$ and $P\ge b^m$, the possible limits of the unconditional proportion fill $[e^{-2},e^{-2(1-1/b)}]$. We prove sharp two-term bounds and stability estimates for avoidance of arbitrary moving intervals under multiplication by $b$. For a separate family of branching doubling relations with two consecutive drifts we prove a lower bound of $1/(50N^3)$ at moduli as small as $N^2$.
\end{abstract}
\maketitle

\section{Lonely times and exact repetitions}\label{intro}
For $y\in\T=\R/\Z$, write $\dist y$ for its distance to zero. Length on $\T$ is normalized to one. Given $N-1$ positive integer speeds, the lonely runner conjecture asks for a time $t$ at which all distances $\dist{vt}$ are at least $1/N$ \cite{survey}. We study the measure of the set where they are all \emph{strictly} larger. Even a single equality can matter for the existence question. We obtain positive measure under specific arithmetic hypotheses.

Consider a moving block $v_0,\ldots,v_{m-1}$ and, optionally, a core of speeds $Pu_1,\ldots,Pu_c$. Our main hypothesis on the block is
\begin{equation}\label{mod}
 b\ge 2,\quad P\ge 2,\quad (v_0,P)=1,\qquad
 v_i\equiv b^iv_0\pmod P\quad(0\le i<m),
\end{equation}
where $b,P$ are integers. All speeds and core quotients are positive integers. The lifts of the residues may be arbitrary. In particular, the speeds need not increase. For $s\in[0,1)$ put
\begin{equation}\label{grid}
 F(s)=\frac1P\#\{0\le x<P:\ x\in\Z,\ 
 \dist{v_i(x+s)/P}>1/N\ \text{for all }0\le i<m\}.
\end{equation}
Writing $t=(x+s)/P$ separates the restrictions on the core from the block. With $U=\{s:\dist{u_js}>1/N\text{ for all }j\}$ in $[0,1)$, the set $G$ of strictly good times in $[0,1)$ for all speeds satisfies
\begin{equation}\label{fibres}
 |G|=\int_U F(s)\,\dd s,\qquad |U|\ge 1-2c/N .
\end{equation}
The identity follows by partitioning $[0,1)$ into $P$ equal intervals. The bound uses the union bound and preservation of length by integer multiplication.

Why might the choice of lifts matter? If $v_{i+1}=bv_i$, a portion of the times excluded by $v_{i+1}$ is already excluded by $v_i$. Adding $P$ to $v_{i+1}$ leaves its residue unchanged and adds $s$ to its phase modulo one. The forbidden interval in the original phase coordinate moves by $-s$. Such a translation can destroy the overlap. The next theorem quantifies the effect even when a chain of equalities breaks and resumes later.

\begin{theorem}\label{arith}
Fix $b\ge2$. Suppose \eqref{mod} holds and $1\le m<N$. Define
\[
 d_i=\min\{d\ge1:i+d<m,\ v_{i+d}=b^dv_i\},\qquad
 W=\sum_{i=0}^{m-1}(1-b^{-d_i}),
\]
with $\min\varnothing=\infty$ and $b^{-\infty}=0$. Put $D_m=(m-\log_b P)_+=\max(0,m-\log_b P)$. Uniformly in the lifts,
\begin{equation}\label{law}
 \int_0^1\big|F(s)-e^{-2W/N}\big|\,\dd s
 \ll_b \frac{\log N+D_m}{N}.
\end{equation}
Consequently $|G|=|U|e^{-2W/N}+O_b((\log N+D_m)/N)$, uniformly in the core. The left side of \eqref{law} can be $\gg_b(\log N)/N$ for $P\ge N b^m$ and $m=\lfloor N/2\rfloor$, and $\gg_b(m-k)/N$ for $P=b^k$ with $1\le k<m$.
\end{theorem}

To compute $W$, group the indices by the rational value $v_i/b^i$. Each gap $d$ between successive indices in one group subtracts $b^{-d}$ from $m$. For an exact geometric progression $W=(1-1/b)m+1/b$. For $v_{i+1}=bv_i+Pq_i$ with every $q_i>0$ we have $W=m$. A return after a missing index also counts. For example, $1,b+P,b^2$ gives $W=3-b^{-2}$.

\begin{corollary}\label{core}
Under the hypotheses of Theorem~\ref{arith}, if $m+c=N-1$, $c\le(1/2-\varepsilon)N$ for fixed $\varepsilon>0$, and $D_m=o(N)$, then
\[
 |G|\ge 2\varepsilon e^{-2}-o(1).
\]
\end{corollary}
\begin{proof}
Use \eqref{fibres}, Theorem~\ref{arith} and $W\le m<N$.
\end{proof}
The condition $D_m=o(N)$ still requires exponential growth of $P$ for blocks of length comparable to $N$. Section~\ref{applications} gives a shorter-block argument for three progressions. Section~\ref{forest} treats a different regime, with polynomial modulus and extra constraints on the lifts.

\section{Two bounds for moving intervals}\label{motion}

Fix an integer $b\ge2$ and let $T y=by$ on $\T$. At times $0\le i<m$, remove an arbitrary arc $H_i$ of length $h$. Endpoints have no effect on length. Write
\[
 S=\big|\{y:T^iy\notin H_i\text{ for }0\le i<m\}\big|,
 \qquad R=-\log S,\qquad \theta=1-1/b .
\]
Throughout Sections~\ref{motion}--\ref{stability}, $h>0$ is sufficiently small in terms of $b$ and $m\ge1$ is unrestricted. All implied constants may depend on $b$ only. Set
\[
 K=\left\lfloor\log_b\frac1{16bh}\right\rfloor,\qquad
 L_a=m(ah+a^2h^2\log_b(1/h)),\qquad B=h+mh^2 .
\]
We may take $h\le 1/(16b^3)$, so $K\ge2$. For $0\le d\le K$, the restriction of $T^d$ to $H_i$ is injective. Define
\begin{align}
 Q&=\sum_{i=0}^{m-1}\ \sum_{\substack{1\le d\le K\\i+d<m}}
       b^{-d}|H_{i+d}\cap T^d H_i|,\label{Q}\\
 J&=\sum_{i=0}^{m-2}|H_{i+1}\setminus T H_i|.\label{J}
\end{align}
Thus $Q$ adds the measures of short pairwise intersections in the starting coordinate. The quantity $J$ measures failures of containment at consecutive times.

\begin{theorem}\label{escape}
For every sequence of these arcs, $S>0$. There are constants $c_b,C_b>0$ such that
\begin{align}
 c_b Q-C_b B &\le L_1-R\le C_b(Q+B),\label{fast}\\
 c_b J-C_b B &\le R-L_\theta\le C_b(J+B).\label{slow}
\end{align}
In particular the supremum and infimum of $R$ are $L_1+O_b(B)$ and $L_\theta+O_b(B)$ respectively.
\end{theorem}

Indeed, fixed arcs centred at $1/b$ give $Q=0$, since the centres of their first $K$ images are zero and $b^Kh\le1/(16b)$. Arcs centred at $T^i z$ give $J=0$ for any $z$. For $m\asymp1/h$ the error $O_b(B)$ is smaller than the logarithmic correction. More generally, as $m\to\infty$ and $h\to0$, one has $R/(mh)\to\theta$ exactly when $J=o(mh)$, and $R/(mh)\to1$ exactly when $Q=o(mh)$.

\subsection*{Relation to previous work}
For a fixed hole, the effect of periodic points on the leading escape rate is classical. Keller and Liverani \cite[(1.1)]{kl} give the periodic-point factor for doubling. Bunimovich and Yurchenko \cite[Theorem~4.5.3]{by} order fixed Markov holes by return time. Dettmann \cite[(13)]{det} exhibits the term $h^2\log_2(1/h)/4$ for a hole at zero. Georgiou, Dettmann and Altmann \cite{gda} study second-order expansions for Markov holes. These precedents account for the constants seen in fixed examples.

Livorati et al.\ \cite{liv} study oscillating and breathing holes for doubling. Freitas, Freitas and Vaienti \cite{ffv} develop extreme value laws for nonstationary processes, and Atnip et al.\ \cite{afgv} study random open interval maps. See also the random holes containing a fixed point in \cite[Example~2.7.3]{afgv2}.

Kong, Sun and Wang \cite[Theorems~1.4, 1.6 and Proposition~5.1]{ksw} obtain sharp dimension endpoints and density criteria for sequences of $b$-adic cylinder holes with $b\ge3$. Their root equations already encode the logarithmic coefficients. With $h=b^{-q}$, the two roots $\lambda,\eta$ give $u=\log(b/\lambda),\log(b/\eta)$ satisfying, respectively,
\[
 1-e^{-u}=\theta h e^{qu},\qquad 1-e^{-u}=h e^{(q-1)u}.
\]
Expanding the small roots gives $u=ah+a^2qh^2+O_b(h^2)$ for $a=\theta,1$. Theorem~\ref{escape} allows arbitrary centres and any sufficiently small common length, includes $b=2$, and gives two-sided bounds in terms of $Q,J$ uniformly in the finite horizon.

In the runner problem, Perarnau and Serra \cite[Proposition~8 and Lemma~13]{ps} use joint events and Hunter's tree inequality. Allikvere \cite[Lemma~4.6]{all} uses a grid of shifts that fixes a divisible block. Pezzullo \cite{pez} obtains measure estimates near dilated arithmetic progressions. The family in \eqref{mod} allows arbitrary lifts of a geometric progression of residues. We use the shift grid to turn these lifts into moving centres. Successive-return weights have precedents. For finitely many correlated maxima on a nonperiodic orbit, the inverse-Jacobian correction of Azevedo et al.\ \cite[Corollary~4.5]{affr} gives the factor $b^{-d}$ for equal lengths and slope $b$. The random-target formula of Amorim, Haydn and Vaienti \cite[Theorem~5 and condition (C4)]{ahv} includes the average of $1-b^{-d}$ in the constant-slope Lebesgue case, with bounded finite return gaps. Theorem~\ref{arith} gives a finite-grid $L^1$ estimate uniform in all lifts and gaps. The cited numbering follows the arXiv versions.

\section{Conditioning on the last visit}\label{last}

Let $C_i$ be the set of positions at time $i$ avoiding all holes from time $i$ on, and set $S_i=|C_i|$. Put $C_i=\T$ and $H_i=\varnothing$ for $i\ge m$. Write
\[
 E_i=H_i\cap T^{-1}C_{i+1},\qquad e_i=|E_i|,\qquad
 S_i=S_{i+1}-e_i,\qquad S_0=S .
\]
Every orbit failing the test has a unique last visit. In the coordinate at time $i$ this gives a disjoint union
\begin{equation}\label{lastid}
 \T\setminus C_i=\bigsqcup_{j=i}^{m-1}T^{-(j-i)}E_j.
\end{equation}
For an arc $A$, any measurable $D\subset\T$ and any integer $k\ge0$,
\begin{equation}\label{mix}
 \big||A\cap T^{-k}D|-|A||D|\big|\le b^{-k}|D|.
\end{equation}
In fact the $b^k$ preimages of a point form an equally spaced grid. Their count in $A$ differs from $b^k|A|$ by at most one. If $T^k$ is injective on $A$, the intersection on the left before subtraction has measure $b^{-k}|T^k A\cap D|$.

\begin{lemma}\label{density}
One has $S_i>0$ and $0\le x_i:=e_i/S_{i+1}\le2h$ for all $i$. For any arc $A$ and integer $\ell\ge0$,
\begin{equation}\label{densityeq}
 |A\cap T^{-\ell}C_j|=S_j\big(|A|+O_b(h b^{-\ell})\big).
\end{equation}
\end{lemma}
\begin{proof}
Proceed backwards. If the assertions on $S_r,x_r$ hold for $r\ge j$, then by \eqref{lastid} and \eqref{mix} the absolute error in \eqref{densityeq} is at most
\[
 \sum_{r\ge j} b^{-(\ell+r-j)}e_r
 \le \frac{2h b^{-\ell} S_j}{1-2h}
       \sum_{a\ge0}\big(b(1-2h)\big)^{-a}.
\]
Here $S_{r+1}/S_j\le(1-2h)^{-(r+1-j)}$, and the factor multiplying $h b^{-\ell}S_j$ after summation is $2/(1-2h-1/b)\le5$. To pass from $j=i+1$ to $i$, bound $e_i$ by $|H_i\cap T^{-(K+1)} C_{i+K+1}|$. Formula \eqref{densityeq} for this later set gives
\[
 e_i/S_{i+1}\le (1-2h)^{-K}h(1+5b^{-K-1})\le (32/31)h(1+5/8)<2h .
\]
Indeed $Kh\le K/(16b^{K+1})\le1/64$, so $(1-2h)^K\ge1-2Kh$. Hence $S_i>0$. The induction starts with the empty tail.
\end{proof}

In particular $1\le S_{j+t}/S_j\le(1-2h)^{-2K}\le 2$ for $0\le t\le 2K$. With $x_j=0$ for $j\ge m$, introduce
\begin{align*}
 p_i&=\sum_{d=1}^K b^{-d}
       \frac{|E_{i+d}\cap T^dH_i|}{S_{i+1}},
 &z_i&=\sum_{d=1}^K b^{-d}
       \frac{|E_{i+d}\setminus T^dH_i|}{S_{i+1}} .
\end{align*}
Splitting the points of $H_i$ that survive after time $i+K$ according to their last visit, and using injectivity up to time $K$, gives the exact equality
\[
 S_{i+1}(x_i+p_i)=|H_i\cap T^{-(K+1)} C_{i+K+1}|
 \qquad (i<m).
\]
By Lemma~\ref{density} and $S_{i+K+1}/S_{i+1}=\prod_{d=1}^K(1-x_{i+d})^{-1}$,
\begin{align}
 x_i+p_i&=h+h\sum_{d=1}^K x_{i+d}+O_b(h^2),\label{rec1}\\
 p_i+z_i&=\sum_{d=1}^K b^{-d} x_{i+d}+O_b(h^2).\label{rec2}
\end{align}
The quadratic remainder of the product costs $O_b(h^3 K^2)=O_b(h^2)$ after multiplication by $h$. In \eqref{rec2} one uses $S_{i+d+1}/S_{i+1}=1+O_b(dh)$ and $\sum d b^{-d}<\infty$.

Put $X=\sum_i x_i$, $Y=\sum_i p_i$, $Z=\sum_i z_i$, with indices from $0$ to $m-1$. We have $R=X+O_b(mh^2)$ by expanding $-\log(1-x_i)$. Summing \eqref{rec1} and then using \eqref{rec2} gives
\begin{align}
 (1-Kh)R&=mh-Y+O_b(B),\label{sum1}\\
 (\theta^{-1}-Kh)R&=mh+Z+O_b(B).\label{sum2}
\end{align}
Indeed $\sum_i\sum_{d=1}^K x_{i+d}=KX+O(hK^2)$ because at most $d$ initial indices are lost at lag $d$. Multiplication by $h$ makes this error $O_b(h^2K^2)=O_b(h)$. With weights $b^{-d}$ the analogous error is $O_b(h)$, and extending the geometric sum to infinity costs $O_b(mh^2)$. For $a=1,\theta$,
\[
 \frac{mh}{a^{-1}-Kh}=L_a+O_b(mh^2),
\]
since $K=\log_b(1/h)+O_b(1)$ and $h K^2$ is bounded. Thus the endpoint bounds already follow from $Y,Z\ge0$. We next identify how close a sequence comes to them.

\section{Geometric stability}\label{stability}
\subsection*{Short intersections and fast escape}
For $j=i+d<m$ with $1\le d\le K$, put $A=H_j\cap T^dH_i$. This is an arc up to null sets, possibly empty, since the two lengths sum to less than one. The set
$A\cap T^{-(K+1)}C_{j+K+1}$ contains $A\cap E_j$. The excess is at most
\[
 |H_j\cap T^{-(K+1)}C_{j+K+1}|-e_j=S_{j+1}p_j .
\]
Apply Lemma~\ref{density} to $A$ and use $1\le S_{j+K+1}/S_{i+1}\le 2$ for small $h$. This gives
\[
 |A|-2p_j-O_b(h^2)
 \le \frac{|A\cap E_j|}{S_{i+1}}
 \le 2|A|+O_b(h^2).
\]
Summing with weights $b^{-d}$ shows $Y\le2Q+O_b(mh^2)$ and $Q\le(1+2/(b-1))Y+O_b(mh^2)$. Equation \eqref{sum1} proves \eqref{fast}.

\subsection*{Consecutive containment and slow escape}
Write $A_k=H_k\setminus T H_{k-1}$ and $g_k=|A_k|$ for $1\le k<m$. Put $A_k=\varnothing$ and $g_k=0$ for $k\ge m$. Each $A_k$ is an arc up to endpoints, since $|T H_{k-1}|=bh>h$ for $k<m$. We prove
\begin{equation}\label{comparison}
 Z\ll_b J+mh^2,\qquad J\ll_b Z+mh^2 .
\end{equation}

First, for $1\le d\le K$ one has
\[
 H_{i+d}\setminus T^d H_i\ \subset\
 \bigcup_{r=1}^d T^{d-r} A_{i+r}.
\]
This follows by iterating $H_{k}\subset T H_{k-1}\cup A_k$. In the summand for $z_i$, the part from $r$ is at most
\[
 \frac{b^{-r}}{S_{i+1}}\,
 |A_{i+r}\cap T^{-(d-r)}E_{i+d}|,
\]
by injectivity on $A_{i+r}$. For fixed $r$, these preimages are disjoint as $d$ runs from $r$ to $K$, because they prescribe different last visits. They all avoid holes from $i+2K+1$ onwards. Hence
\begin{align*}
 z_i&\le\sum_{r=1}^K\frac{b^{-r}}{S_{i+1}}
 |A_{i+r}\cap T^{-(2K+1-r)}C_{i+2K+1}|\\
 &\le 2\sum_{r=1}^K b^{-r}g_{i+r}+O_b(h^2).
\end{align*}
The last line uses Lemma~\ref{density} with lag at least $K+1$. Summing proves the first bound in \eqref{comparison}.

For the converse fix $0\le i<m-1$. If $H_{i+1}$ meets $T H_i$, their union is contained in an arc of length at most $(b+1)h$. The maps $T^{d-1}$ are injective on this arc for $1\le d\le K$. In particular
\[
 T^{d-1} A_{i+1}\ \cap\ T^d H_i=\varnothing
\]
up to endpoints. Split $A_{i+1}\cap T^{-K}C_{i+K+1}$ by its last visit, necessarily between $i+1$ and $i+K$. The part with last visit at $i+d$ has length at most $b^{-(d-1)}|E_{i+d}\setminus T^d H_i|$. Therefore
\[
 S_{i+K+1}\big(g_{i+1}+O_b(h^2)\big)
 =|A_{i+1}\cap T^{-K}C_{i+K+1}|\le bS_{i+1} z_i .
\]

If the arcs are disjoint, $g_{i+1}=h$ and $z_i\ge x_{i+1}/b$. To handle a small $x_{i+1}$, set $w_j=\sum_{d=0}^K b^{-d}x_{j+d}$. Equations \eqref{rec1}--\eqref{rec2} imply
\[
 w_j=h+z_j+O_b(Kh^2)\quad(j<m),\qquad w_j=0\quad(j\ge m).
\]
Since $w_{i+1}-w_{i+2}/b=x_{i+1}-b^{-K-1}x_{i+K+2}\le x_{i+1}$, we get
\[
 b z_i+z_{i+2}/b\ \ge\ \theta h-O_b(Kh^2)\ \ge\ \theta h/2 ,
\]
where $z_j=0$ for $j\ge m$. Thus both cases give the second bound in \eqref{comparison} on summing. Now \eqref{sum2} yields \eqref{slow}, completing the proof of Theorem~\ref{escape}.

\section{From moving intervals to integer speeds}\label{applications}
We prove Theorem~\ref{arith}. From now on take $h=2/N$ and $m<N$. It suffices to take $N$ sufficiently large in terms of $b$, since \eqref{law} for smaller $N$ follows by enlarging the implied constant. Set
\[
 a_i=(v_i-b^iv_0)/P,\quad
 H_i(s)=\{y\in\T:\dist{y+a_i s}\le h/2\}.
\]
For $y=v_0(x+s)/P\bmod1$, the phase $v_i(x+s)/P$ equals $T^iy+a_i s$ modulo one. As $x$ varies, $y$ runs over a translate of the $P$-point grid. If $S(s)$ is the continuous survival probability for these holes, then
\begin{equation}\label{discrep}
 |F(s)-S(s)|\ll_b b^m/P.
\end{equation}
Indeed $T^{-i}H_i(s)$ is a union of $b^i$ closed arcs. Their combined complement has at most $1+\sum_{i<m}b^i$ components, each contributing at most $1/P$ in absolute discrepancy. This also handles grid points at endpoints.

\subsection*{Exact returns}
Use $x_i,p_i,E_i,S_i$ as functions of $s$ in the preceding proof. All are measurable, by finite Boolean operations and integration. If $j=i+d<m$, $1\le d\le K$, and $v_j=b^dv_i$, then $H_j(s)\subset T^d H_i(s)$. Otherwise $a_j-b^d a_i$ is a nonzero integer. Averaging the relative centre over $s$ gives
\begin{equation}\label{cross}
 \int_0^1 |H_j(s)\cap T^d H_i(s)|\,\dd s=b^d h^2
 \qquad (v_j\ne b^dv_i).
\end{equation}
This is the integral of the overlap of two arcs under a uniform translation, by Fubini's theorem.

We have $S_{i+1}\ge(1-2h)^m\gg1$ since $m<N$. Thus all nonexact terms in $p_i$ together have $L^1(\dd s)$ norm $O_b(Kh^2)$ by \eqref{cross}. For an exact term one replaces $e_j/S_{i+1}$ by $x_j$ at cost $O_b(dh^2)$ before multiplication by $b^{-d}$. Terms with $d>K$ have total weighted cost $O_b(h^2)$ by Lemma~\ref{density}. By \eqref{rec1} it follows that
\begin{equation}\label{group}
 M_i:=\sum_{\substack{j\ge i,\ j<m\\v_j/b^j=v_i/b^i}}
 b^{i-j}x_j,\qquad
 \int_0^1 |M_i-h|\,\dd s\ll_b Kh^2 .
\end{equation}
For the next index $j=i+d_i$ in the same group one has $M_i=x_i+b^{-d_i}M_j$. When the group ends, $M_i=x_i$. Subtraction in \eqref{group} yields
\[
 \int_0^1 |x_i-h(1-b^{-d_i})|\,\dd s\ll_b Kh^2 .
\]
Sum over $i$ and use $-\log S(s)=\sum_i x_i+O_b(mh^2)$. Since $u\mapsto e^{-u}$ is $1$-Lipschitz for $u\ge0$, \eqref{discrep} gives the preliminary error $O_b(mKh^2+b^m/P)$.

\subsection*{The cost of a short grid}
Keep just the first
\[
 n=\min\big(m,\max(0,\lfloor\log_b(P/N)\rfloor)\big)
\]
speeds. If $n>0$, their grid error is $O_b(1/N)$. For the empty block take $F_0=1$ and $W_0=0$. Denote the corresponding quantities for the prefix by $F_n,W_n$. Each discarded speed is bad for a fraction $h$ of the original times $t$, so integration over $s$ gives
\[
 0\le\int_0^1(F_n-F)\,\dd s\le (m-n)h.
\]
Appending one index creates at most one new successive gap and increases the weight by a number in $[0,1]$. Thus $0\le W-W_n\le m-n$. Since $m-n\le D_m+\log_b N+1$, applying the preliminary estimate to the prefix proves \eqref{law}. This argument uses no coprimality between $b$ and $P$.

The term involving $D_m$ is necessary. Take $P=b^k$, $1\le k<m$, and $v_i=b^i$. For $r=m-k$ the final $r$ tests depend only on $s$. If $H$ is the arc of length $h$ centred at zero and $Z(s)=\sum_{j=0}^{r-1}\ind_H(T^j s)$, then $F(s)=0$ wherever $Z(s)>0$. By \eqref{mix},
\[
 \int Z=rh,\qquad \int Z^2\le rh+(rh)^2+2rh/(b-1).
\]
Cauchy--Schwarz gives $|\{Z>0\}|\gg_b rh$, as $rh\le2$. Since $e^{-hW}\ge e^{-2}$, this yields the claimed lower bound in $L^1$.

\subsection*{Why a logarithm is necessary}
Let $v_0=1$, $v_{i+1}=bv_i+P$ and $m=\lfloor N/2\rfloor$. Then $W=m$ and
\[
 a_{i+d}-b^d a_i=(b^d-1)/(b-1)=:q_d .
\]
At a fixed gap $1\le d\le K$ an intersection in \eqref{Q} can occur only when $\dist{q_d s}\le (1+b^d)h/2$, independently of $i$. The union of all these exceptional sets has length at most
\[
 \sum_{d=1}^K(1+b^d)h\le Kh+\frac{1}{16(b-1)}<1/2
\]
for large $N$. Elsewhere $Q=0$ and \eqref{fast} gives
\[
 -\log S(s)=mh+mh^2\log_b(1/h)+O_b(h).
\]
Here $mh\to1$, so $e^{-mh}-S(s)\gg_b h\log(1/h)$. If $P\ge N b^m$ then \eqref{discrep} costs only $O_b(h)$. This proves sharpness in $L^1$. Taking $P$ coprime to $b$ gives distinct unit speeds. This example gives no matching logarithmic lower bound for the signed integral.

\subsection*{The range of limiting proportions}
For a full block with no core the formula yields a simple classification.

\begin{corollary}\label{spectrum}
Fix $b\ge2$ and let $m=N-1$ and $D_m=o(N)$. Among sequences of blocks satisfying \eqref{mod}, the possible limits of $|G|$ form the full interval
\[
 [e^{-2},e^{-2(1-1/b)}].
\]
The upper endpoint is approached if and only if all but $o(N)$ adjacent steps satisfy $v_{i+1}=bv_i$. The lower endpoint is approached if and only if for each fixed $d\ge1$ there are $o(N)$ indices with $v_{i+d}=b^dv_i$.
\end{corollary}
\begin{proof}
We have $\theta m\le W\le m$. In $W-\theta m$ each summand is zero for $d_i=1$ and lies in $[b^{-1}-b^{-2},b^{-1}]$ otherwise. For the lower endpoint one needs $\sum_i b^{-d_i}=o(N)$. Each equality at gap $d$ contributes at least $b^{-d}$ to this sum at its starting index. Conversely, if every fixed gap occurs $o(N)$ times, the indices with $d_i\le A$ contribute $o(N)$ for fixed $A$, and the rest contribute at most $Nb^{-A}$. Let $A$ tend to infinity. The two assertions follow from Theorem~\ref{arith}.

For attainability take $v_0=1$, $P\ge b^m$ and use $r$ exact steps, taking $v_{i+1}=bv_i+P$ at every other step. The sequence $v_i/b^i$ is constant on exact runs and increases strictly at each other step. Thus $W=m-r/b$. Varying the limit of $r/m$ over $[0,1]$ gives all the stated values, even with distinct increasing speeds.
\end{proof}

\subsection*{Several blocks at a smaller modulus}
The absolute error in \eqref{law} allows restriction to the same core for multiple blocks.

\begin{corollary}\label{three}
Let $c=\lfloor2N/5\rfloor$ and $m=N-1-c$. In addition to $c$ core speeds $Pu_j$, suppose the other speeds can be partitioned into three blocks of lengths $m_j=N/5+O(1)$, each satisfying \eqref{mod} with $b=2$ and the same $P$. If $(N/5-\log_2 P)_+=o(N)$ then
\[
 \liminf_{N\to\infty}|G|\ge (3e^{-2/5}-2)/5>0.
\]
\end{corollary}
\begin{proof}
Write $F_j(s)$ for the good proportion for block $j$. The three blocks use the same $P$ shifts, so their joint good proportion is at least $\sum_j F_j(s)-2$. By \eqref{law} and $W_j\le m_j$, each integral $\int_U F_j(s)\,\dd s$ is at least $|U|e^{-2/5}-o(1)$. Thus $|G|\ge |U|(3e^{-2/5}-2)-o(1)$. Use $|U|\ge1/5$ and $\log(3/2)>2/5$, the latter by the strict midpoint bound for $1/x$ on $[1,3/2]$.
\end{proof}

\subsection*{A short grid with distinct unit speeds}
In the earlier example $P=b^k$ the grid collapses completely for the tail. One might hope that requiring every speed and $b$ to be units removes this source of error. The following construction shows a different obstruction. Here there is no core.

\begin{proposition}\label{coprime}
Fix $b\ge2$, put $a=b+1$, and let $m=k+r<N$ with $1\le r\le k$ and $k$ sufficiently large. Take
\[
 P=b^k-a,\qquad v_j=b^j\quad(0\le j<k),\qquad
 v_{k+j}=a b^j\quad(0\le j<r).
\]
The integer speeds are pairwise distinct and each is coprime to $P$. They satisfy \eqref{mod} and $(b,P)=1$. With $h=2/N$,
\begin{equation}\label{twoblocks}
 |G|=\exp\big(-\theta h(m-r/a)\big)+O_b((\log N)/N).
\end{equation}
In particular, if $r/\log N\to\infty$, then $|G|-e^{-hW}\gg_b D_m/N$.
\end{proposition}

\begin{proof}
The congruence follows from $b^k\equiv a\pmod P$. Both $a$ and $b$ are coprime to $P$, and $a$ is not a power of $b$. The two groups have distinct values of $v_i/b^i$, so $W=\theta m+2/b$.

Compute the actual measure using $T^j t$ directly. For the arc $H$ of length $h$ centred at zero put
\[
 A=H\cup\{y:ay\in H\},\qquad
 B_i=\begin{cases} A&0\le i<r,\\ H&r\le i<k,\\
 \varnothing&i\ge k.\end{cases}
\]
We must avoid $B_i$ at time $i$. The components of $A$ have centres $\ell/a$ for $0\le\ell<a$, with length $h$ at zero and $h/a$ elsewhere. Thus $|A|=(2-1/a)h$. Multiplication by $b$ permutes the centres and fixes zero. For $0\le d\le K$, the images of these arcs remain disjoint since $b^dh\le1/(16b)<1/a$. Hence $T^d$ is injective on $B_i$ and $T^d B_i\supset B_{i+d}$.

Use the sets $C_i,E_i$ and measures $S_i,e_i$ of Section~\ref{last} for $B_i$ in place of $H_i$. Write $\beta_i=|B_i|$ and $w_i=\sum_{d\ge0} b^{-d}e_{i+d}$. We claim
\[
 w_i=\beta_i S_{i+1}+O_b(Kh^2)\qquad(0\le i<k).
\]
In fact, splitting by the last visit gives
\[
 |B_i\cap T^{-(K+1)}C_{i+K+1}|=\sum_{d=0}^K b^{-d}e_{i+d}
\]
by the injectivity and containment above. By \eqref{lastid} and \eqref{mix} applied to each component, the left side differs from $\beta_i S_{i+K+1}$ by at most $a\sum_{d>K}b^{-d}e_{i+d}=O_b(h^2)$, since $e_j\le2h$. The omitted tail of $w_i$ satisfies the same bound. Finally $S_{i+K+1}-S_{i+1}\le2Kh$, proving the claim.

Put $\lambda_i=\beta_i-\beta_{i+1}/b\in[0,2h]$. Subtraction gives $e_i=w_i-w_{i+1}/b=\lambda_i S_{i+1}+O_b(Kh^2)$, since $S_{i+2}-S_{i+1}\le2h$. Iterating from $S_k=1$ with factors in $[0,1]$ yields
\[
 |G|=S_0=\prod_{i<k}(1-\lambda_i)+O_b(kKh^2)
 =\exp\Big(-\sum_{i<k}\lambda_i\Big)+O_b(kKh^2).
\]
Now $\sum_{i<k}\lambda_i=\theta h(m-r/a)+(2-1/a)h/b$, proving \eqref{twoblocks}. Since $hW\le2$, the gap between the two exponentials is at least $e^{-2}\theta hr/a$. Also $D_m=r+O_b(b^{-k})$, giving the conclusion.
\end{proof}

For example $m=N-1$, $r=\lceil\sqrt N\rceil$ gives a signed error of order $N^{-1/2}$ for distinct unit speeds.

\section{A polynomial modulus for a branching family}\label{forest}
For polynomial moduli we count the extra shifts excluded by each family of children. We build on the public Lean results \cite{lean} on common bad shifts, a weighted forest criterion and a safe seed for consecutive drifts.

\begin{theorem}\label{branch}
Let $N\ge20$, $P\ge N^2$, $D\ge6N$ be integers, $c=\lfloor2N/5\rfloor$, $m=N-1-c$. Take $c$ core speeds $Pu_j$ with $1\le u_j\le4N/5$ and $m$ positive integer speeds $v_i$. Assign to all but at most $c$ of the $v_i$ a single earlier parent $v_j$ such that
\[
 v_i=2v_j+Pq_i,\qquad q_i\in\{D,D+1\}.
\]
Call unassigned indices roots. Suppose every root and every parent has speed coprime to $P$. Let $f$ be the number of parents with children of both types. Then
\begin{equation}\label{bf}
 |G|\ge\frac1{N^3}\left(\frac1{50}+\frac f{48}\right).
\end{equation}
\end{theorem}

\begin{proof}
Put $A=D+1/2$. For each integer $A/N<z\le7A/(6N)$ take the interval
\[
 I_z=\left[\frac zA-\frac1{3N(D+1)},\frac zA\right].
\]
We have $z/A-1/N\ge1/(2NA)$ by integrality of $2Nz-2D-1$. Hence $1/N<s\le7/(6N)$ throughout $I_z$, which gives $1/N<u_js\le14/15<1-1/N$. Also for $q=D,D+1$,
\begin{equation}\label{seed}
 |qs-z|\le\frac7{12N}+\frac1{3N}<\frac1N.
\end{equation}
The intervals are disjoint since their endpoints are spaced by $1/A$. Their number is at least $\lfloor A/(6N)\rfloor\ge A/(12N)$. Consequently their union has length at least $A/(36N^2(D+1))\ge1/(40N^2)$. Reflection $s\mapsto1-s$ gives a disjoint second family also good for the core, with the same number of good shifts by $x\mapsto P-1-x$.

Fix $s\in I_z$ and $t=(x+s)/P$. A root excludes at most $2P/N+1$ shifts. Consider the parent phase $y=v_jt\bmod1$. Since $Pqt=q(x+s)$, the child excludes the preimage of the closed bad arc under $y\mapsto 2y+qs$. With $\delta=qs-z$, this preimage consists of two arcs of length $1/N$, centred at $-\delta/2$ and $1/2-\delta/2$. The first is contained in the parent's bad arc by \eqref{seed}. Only the second can exclude a new shift. As the parent is a unit modulo $P$, the second contains at most $P/N+1$ shifts.

For two children of different types the two second arcs have centres separated by $s/2$. Their union lies in an arc of length
\[
 1/N+s/2\le19/(12N).
\]
Hence one such sibling pair per counted parent saves at least $5P/(12N)$ compared with two separate bounds. To see that these savings can all be used, cover the bad union by the root sets and the second arcs pulled back by their respective parent phases. Every bad nonroot either lies in its second arc or has a bad parent, and the parent indices decrease strictly.

With $r\le c$ roots, the bad proportion is thus at most
\[
 \frac{m+r}{N}+\frac{m}{P}-\frac{5f}{12N}.
\]
Since $m+r\le N-1$ and $m\le3N/5$, the good proportion is at least $(2/5+5f/12)/N$. Integrating over both families, of total length at least $1/(20N^2)$, proves \eqref{bf}.
\end{proof}

\begin{example}
Let $N=5k$ with $k\ge4$, $P$ a power of two at least $N^2$, and $D=6N$. Use core quotients $1,\ldots,2k$ and roots $1,3,\ldots,4k-1$. Give $\lfloor(k-1)/2\rfloor$ roots both children, and another root one child if needed to obtain $k-1$ children. The even leaves are distinct since $8k<P$. This gives $m=3k-1$ and a lower bound of order $N^{-2}$.
\end{example}

\subsection*{Scope and verification}
Theorems~\ref{arith} and \ref{branch} impose different restrictions on the lifts and modulus. Neither settles the general conjecture. Proposition~\ref{coprime} leaves open whether requiring the speeds to increase in modular order improves the short-grid error.

For prime $P>N^2$ the earlier Lean result on consecutive drifts \cite{lean} supplies one seed and one good shift under its hypotheses. The new theorems here have not been formally verified.

\subsection*{Methodology and attribution}
OpenAI Codex (GPT-6) generated the main arguments and most of the text. It assisted with searches, separate AI review and exact Python checks of sample last-visit identities, weights and shifts. No proof relies on these checks. This work grew from the author's contributions as \texttt{csp233} to Goldbach Proofs \cite{lean}. Section~\ref{forest} uses the project's phase grid of denominator $2D+1$ and forest counting strategy.


\begin{thebibliography}{AFGV2}

\bibitem[All]{all}
J. Allikvere, \emph{Fourteen and fifteen lonely runners}, preprint (2026).
\ar{2609.02604v2}.

\bibitem[AFGV]{afgv}
J. Atnip, G. Froyland, C. Gonz\'alez-Tokman and S. Vaienti,
\emph{Thermodynamic formalism for random interval maps with holes},
preprint (2021). \ar{2103.04712}.

\bibitem[AFGV2]{afgv2}
J. Atnip, G. Froyland, C. Gonz\'alez-Tokman and S. Vaienti,
\emph{Thermodynamic formalism and perturbation formulae for quenched random open dynamical systems},
preprint (2024 version). \ar{2307.00774v2}.

\bibitem[AFFR]{affr}
D. Azevedo, A. C. M. Freitas, J. M. Freitas and F. B. Rodrigues,
\emph{Clustering of extreme events created by multiple correlated maxima},
Physica D \textbf{315} (2016), 33--48. \ar{1505.01553}.

\bibitem[AHV]{ahv}
L. Amorim, N. Haydn and S. Vaienti,
\emph{Compound Poisson distributions for random dynamical systems using probabilistic approximations},
Stochastic Process. Appl. \textbf{179} (2025), 104511. \ar{2402.02759}.

\bibitem[BY]{by}
L. Bunimovich and A. Yurchenko,
\emph{Where to place a hole to achieve a maximal escape rate},
preprint (2008). \ar{0811.4438}.

\bibitem[C]{lean}
S. Cheng (\texttt{csp233}), Goldbach Proofs contributors,
\emph{Lonely Runner} (2026).
Lean files for common bad shifts at coprime ratios
(\src{f4ff40566a7a191483b5c14a970780d64fece89e}{CommonBadShiftsAtCoprimeRatios}{f4ff4056}),
weighted ratio forests
(\src{170955c4cde9b9d86c3f600fb064df6baa1c415a}{WeightedRatioForestSafeShift}{170955c4})
and consecutive drifts
(\src{be5228433eb5deab531f09f164711524ce2903de}{ConsecutiveDriftsAdmitASafeSeed}{be522843}).
See also the contribution by \texttt{ustc-major},
\src{a864c4d91de97f31175f95876db44c43de04bef0}{PrimeBlockRatioForestAndRationalCollision}{a864c4d9}
on a prime block and rational collisions.

\bibitem[D]{det}
C. Dettmann, \emph{Open circle maps: small hole asymptotics},
Nonlinearity \textbf{26} (2013), 307--317. \ar{1112.5390}.

\bibitem[FFV]{ffv}
A. C. M. Freitas, J. M. Freitas and S. Vaienti,
\emph{Extreme value laws for non stationary processes generated by sequential and random dynamical systems},
preprint (2017 version). \ar{1510.04357v3}.

\bibitem[GDA]{gda}
O. Georgiou, C. P. Dettmann and E. G. Altmann,
\emph{Faster than expected escape for a class of fully chaotic maps},
Chaos \textbf{22} (2012), 043115. \ar{1207.7000}.

\bibitem[KL]{kl}
G. Keller and C. Liverani, \emph{Rare events, escape rates and quasistationarity: some exact formulae},
J. Stat. Phys. \textbf{135} (2009), 519--534. \ar{0810.2229}.

\bibitem[KSW]{ksw}
D. Kong, B. Sun and Z. Wang, \emph{Open dynamical systems with a moving hole},
Adv. Math. \textbf{484} (2026), 110710. \ar{2505.02336v2}.

\bibitem[LGDL]{liv}
A. L. P. Livorati, O. Georgiou, C. P. Dettmann and E. D. Leonel,
\emph{Escape through a time-dependent hole in the doubling map},
Phys. Rev. E \textbf{89} (2014), 052913. \ar{1312.7030}.

\bibitem[PS1]{ps}
G. Perarnau and O. Serra, \emph{Correlation among runners and some results on the Lonely Runner Conjecture},
preprint (2015 version). \ar{1407.3381v3}.

\bibitem[PS2]{survey}
G. Perarnau and O. Serra, \emph{The Lonely Runner Conjecture turns 60},
survey (2025 version). \ar{2409.20160v3}.

\bibitem[P]{pez}
L. Pezzullo, \emph{Stability and inverse stability for the Lonely Runner problem near dilated arithmetic progressions},
\href{https://hexagonmath.org/abs/2612.11205v1}{Hexagon 2612.11205v1} (2026).

\end{thebibliography}
\end{document}